\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Universality of block counts in Latin squares},pdfauthor={Emma Vine},
  pdfsubject={Local probabilities for block counts under independent random partitions},
  pdfkeywords={Latin square, orthogonal array, local limit theorem, lattice, total variation}}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\DeclareMathOperator{\Prob}{\mathbb P}
\DeclareMathOperator{\E}{\mathbb E}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\law}{\mathcal L}
\newcommand{\D}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cB}{\mathcal B}
\newcommand{\fT}{T^{\circ}}
\newcommand{\wh}{\widehat}
\newcommand{\tp}{\mathsf T}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[1]

\newcommand{\leanabstract}{The theorems, propositions and corollaries have been verified in Lean 4.}
\newcommand{\leansection}{%
\section*{Formal verification}

\begingroup\emergencystretch=2em
The formalization uses Lean 4.36.0 with Mathlib 4.36.0.
The file \texttt{Challenge.lean} states the results in the namespace
\texttt{LatinBlocks}. The file \texttt{Solution.lean} proves them.
Each axis has a reference colour \texttt{none}. The three uniform
distributions on colourings are multiplied, and events of the
complete table can be arbitrary subsets. The parameter
\texttt{scale} is $n^{1/160}$, so $h$ and $H$ are its fourth and
seventh powers.

\Cref{thm:latin} is \texttt{latin\_bound}, with \texttt{degenerate}
for an axis with one class. For \cref{thm:equal,cor:balance} see
\texttt{latin\_balanced}, \texttt{number\_eq}, \texttt{simple\_bound}
and \texttt{balanced}. The proof of \cref{thm:local} uses the original
Fourier cube and scales the covariance blocks before integration.
See \texttt{positive\_definite} for $V$ and \texttt{lattice\_local}
for the support, central probabilities and the tail~\eqref{eq:tail}
for every fixed $\rho>0$. For the central estimate take $\rho=1$.
The combination of \texttt{comparison} and \texttt{variation} gives
\cref{thm:overlap}. The latter constructs an event attaining the
distance. See \texttt{mean\_free} and \texttt{covariance\_delta}
for \cref{prop:moments}, \texttt{families} and \texttt{orthogonal}
for \cref{cor:mols}, and \texttt{obstruction} for the two lattices
in the example. The four encodings use independent partitions of
the three roles. For \cref{thm:moduli} see \texttt{residue\_boxes}
and \texttt{joint\_threshold}. The profile and lower bound in
\cref{prop:profile} are in \texttt{residue\_profile}.\par\endgroup

The formal results concern the discrete counting model. They exclude
the discussion of earlier weak convergence results,
including~\eqref{eq:prior}, and the observation about using a single
set in the three roles of a Steiner triple system.
}

\begin{document}
\title{Universality of block counts in Latin squares}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{January 1, 2027}
\begin{abstract}
Partition the rows, columns and symbols of a fixed Latin square of
order $n$ independently and uniformly into labelled classes of given
sizes. Count the cells in each triple of classes.
For any two Latin squares the laws of the entire table are within
$O(n^{-21/160})$ in total variation if all class proportions are at
least $n^{-1/40}$. We count triples of partitions giving equal counts
in all blocks. The proof gives a relative local limit theorem in growing
dimension for integer vector arrays with constant line sums and bounded
absolute line sums, provided the frequent entries generate a full-rank
lattice containing all entries. For equal line sums and Gram matrices,
lattice indices determine the leading term of the overlap.
Applications include mutually orthogonal Latin squares.
For fixed numbers of classes with proportions bounded away from zero,
the free counts are asymptotically uniform in joint relative error
modulo prescribed integers exactly when the largest modulus is $o(n)$.
\leanabstract
\end{abstract}
\maketitle
\section{Introduction}

How much can one learn about a Latin square from a table of block
counts? For instance, split the rows in half, do the same for the
columns and the symbols, and count the cells in each of the eight
blocks. The count in any one block determines the other seven.
When $4\mid n$ we will show that every Latin square of order $n$
has
\[
  (1+o(1))\,\frac{8}{n\sqrt{2\pi}}\binom{n}{n/2}^{\!3}
\]
choices of three halves that give exactly $n^2/8$ cells in every
block. We give a formula for a growing number of classes, and
an absolute bound on how much the probability of any event defined
by the table can vary with the square.

Let $L$ be a Latin square of order $n$, so that each row and each
column is a permutation of the symbols. Choose independently three
uniform partitions into labelled classes of prescribed sizes, one
each on the rows, columns and symbols. For classes $A,B,C$ in that
order, record
\[
  T_L(A,B,C)=\#\{(x,y)\in A\times B:L(x,y)\in C\}.
\]
The observation is the table of counts with its class labels.
The partitions themselves are forgotten. We write
$\TV(P,Q)=\sup_E\abs{P(E)-Q(E)}$.

\begin{theorem}\label[theorem]{thm:latin}
Suppose every class on each of the three axes has size at least
$n^{39/40}$. For any two Latin squares $L,L'$ of order $n$, using
the same lists of class sizes,
\[
  \TV(\law(T_L),\law(T_{L'}))=O(n^{-21/160}).
\]
The constant is absolute. The numbers and sizes of the classes
may differ between axes.
\end{theorem}

\begin{theorem}\label[theorem]{thm:equal}
Take $2\le q\le n^{1/40}$ with $q\mid n$ and $q^3\mid n^2$.
Use $q$ classes of equal size on each axis. Uniformly in $L$ and $q$,
\begin{equation}\label{eq:equal}
 \Prob\bigl(T_L\equiv n^2/q^3\bigr)
 =
 \bigl(1+O(n^{-21/160})\bigr)
 q^{3q(q-1)^2/2}
 \left(\frac{n-1}{n^2\sqrt{2\pi}}\right)^{\!(q-1)^3}.
\end{equation}
The number of triples of partitions giving this table is the
probability times $\bigl(n!/((n/q)!)^q\bigr)^3$.
\end{theorem}

Here $\equiv$ with no modulus means equality in every entry.
Thus even for a prescribed square every sufficiently large admissible
order allows perfect balance in this range. We do not know whether
\cref{thm:latin} holds for equal classes throughout $q^3=o(n)$.

\subsection{Which object is fixed?}
The counts form an amalgamated Latin square. Their two-dimensional
margins are prescribed. For example, summing over $C$ gives
$\abs A\abs B$. Hilton's reconstruction theorem says that every
nonnegative integer table with these margins can be realized by
\emph{some} Latin square. We use the formulation in Courtiel and
Vaughan~\cite[Theorem~4]{CV}, see also Hilton~\cite{Hilton}.
For the original attribution to Hilton's 1980 paper~\cite{Hilton80}
we follow Hilton and Wojciechowski~\cite{HW}.
In the central region specified below we prove realizability for
\emph{every} square, with a relative estimate for the number of choices.

A different enumeration fixes the partitions and counts the Latin
squares having a prescribed table. Traverso Gianini~\cite{TG}
announces a logarithmic asymptotic for this problem for bounded
numbers of classes and entries of order $n^2$. We have seen only an
indexed abstract of that work. Dividing such a count by the total
number of squares gives the average of our probability over all
squares, by independent relabelling of the three axes.

\subsection{Earlier limit theorems}
The $n^2$ triples $(x,y,L(x,y))$ form an orthogonal array with
three columns and strength two. The randomization by independent
permutations of levels is classical in sampling
theory~\cite{Owen}. Loh~\cite{Loh96} proved a central limit theorem
in this setting under moment conditions, as described in his later
paper~\cite{Loh08}. He and Qian~\cite[Corollary~3.6]{HQ} give a
multivariate theorem for continuous functions of randomized
orthogonal arrays without coincidence defect, with index fixed or
$o(n)$. Here the index is one.

In particular, at fixed dimension the weak Gaussian limit of the
block counts for convergent proportions follows by approximation.
Here are details for a Latin square. Use intervals for the classes
and add independent uniform jitter within each occupied mesh cube
of side $1/n$ after permuting the levels. Aligned block indicators
are unchanged. For $g\in L^2([0,1]^3)$ let $g_n$ be its cube averages
and $P$ the projection obtained by centring in each variable.
For $n\ge2$ the variance of $n^{-1}$ times the sum of $g$ on the
$n^2$ points is
\begin{equation}\label{eq:prior}
 \norm{g-g_n}_2^2+\left(\frac n{n-1}\right)^2\norm{P g_n}_2^2
 \le 4\norm g_2^2 .
\end{equation}
The first term is conditional variance from the jitter. For the
second, expand the mesh function in products of coordinate indicators
and use the covariance calculation in \cref{prop:moments} with
singleton classes and an empty reference class. Density of continuous
functions and convergence
in $L^2$ of the moving boxes give the assertion for centred sums.
Weak convergence alone leaves open both the probability of a single
table and the distance in \cref{thm:latin}.

\subsection{Method}
Kuperberg, Lovett and Peled~\cite[Theorem~4.1]{KLP} prove a
high-dimensional lattice local limit theorem for sums of independent
Bernoulli variables with prescribed vector coefficients, under
transitivity and bounded integral basis hypotheses. Our coefficients
are themselves random. We first expose the row and column classes.
Given these, we can sample the symbols independently if we impose
their final class sizes by Fourier inversion. A real tilt gives
relative accuracy at each central table. The main difficulty is to
control the remaining frequencies. We resample a small set of rows
so that many column--symbol pairs see a single changed row. The
column colours then force cancellation on average.

\Cref{sec:arrays} states the general result for integer vectors.
We give its consequences for balance, several squares and arithmetic
obstructions in \cref{sec:applications}. The proof of the local
estimate occupies \cref{sec:conditioning,sec:gram,sec:central,sec:outside,sec:inversion}.
We compare the laws on two lattices in \cref{sec:overlap} and
determine the scale for joint uniformity of residues in
\cref{sec:congruences}.

\newpage
\section{A local theorem for arrays}\label{sec:arrays}

Let $A=(A_{xyz})$ be an array indexed by three sets of $n$ letters.
Each entry, called a mark, belongs to $\Z^D$. A line is obtained by
fixing two of the three letters. We fix positive integers $D,\Lambda$
and a real $\delta>0$. We require, on every line $F$,
\begin{equation}\label{eq:lines}
 \sum_{(x,y,z)\in F} A_{xyz}=\lambda,\qquad
 \sum_{(x,y,z)\in F}\norm{A_{xyz}}_1\le\Lambda.
\end{equation}
The same vector $\lambda$ is used in all three directions. We allow
negative entries. Write
\[
 G=\frac1{n^2}\sum_{x,y,z} A_{xyz} A_{xyz}^{\tp}.
\]
A mark is frequent if it occurs at least $\delta n^2$ times. Let
$\Gamma\subseteq\Z^D$ be the lattice generated by the frequent marks.
Our arithmetic hypothesis is
\begin{equation}\label{eq:lattice}
 \operatorname{rank}\Gamma=D,\qquad A_{xyz}\in\Gamma
 \quad\text{for every }x,y,z.
\end{equation}
Write $d_\Gamma=[\Z^D:\Gamma]$.

Use the random partitions of the introduction with $i+1,j+1,k+1$
classes respectively, where $i,j,k\ge1$. Denote the class proportions
by $p,q,r$ and the labels by $\alpha,\beta,\gamma$, starting at zero
on each axis. They may all depend on $n$. Set
\[
 h=n^{1/40},\qquad H=h^{7/4},\qquad
 \eps_n=n^{-21/160}=\frac{h^6H^5}{\sqrt n}.
\]
Assume
\begin{equation}\label{eq:size}
 p_\alpha,q_\beta,r_\gamma\ge h^{-1}
 \quad\text{for all }\alpha,\beta,\gamma.
\end{equation}
In particular the numbers of classes are at most $h$.

The table $T$ records the sum of the marks in each block. Let $\fT$
be the restriction to $\alpha,\beta,\gamma\ne 0$, with
$a=ijk$ blocks and $b=Da$ scalar coordinates. The superscript circle
on a probability vector also omits its zeroth entry. Given $\lambda$
and the sizes, the restriction is injective on the possible tables.
Indeed
\[
 \sum_\gamma T_{\alpha\beta\gamma}
    = n^2p_\alpha q_\beta\lambda
\]
and there are two analogous identities. Complete the last coordinate
for positive $\alpha,\beta$, then the second for positive $\alpha$,
and finally the first. If one axis has just one class the entire table
is deterministic.

Put $C_p=\diag(p^\circ)-p^\circ(p^\circ)^\tp$ and similarly for the
other two axes. Define
\begin{equation}\label{eq:parameters}
 \mu=\lambda\otimes(n^2p^\circ)\otimes q^\circ\otimes r^\circ,
 \qquad V=G\otimes C_p\otimes C_q\otimes C_r .
\end{equation}
We identify the entries with vectors in the order used in this
tensor product. For a target $u$ write
\[
 v=(u-\mu)/n,\qquad R(u)^2=v^\tp V^{-1}v .
\]
The following theorem uses $V$ for the Gaussian approximation.
The exact covariance is given in \cref{prop:moments}.

\begin{theorem}[Local probabilities]\label[theorem]{thm:local}
Under \eqref{eq:lines}, \eqref{eq:lattice} and \eqref{eq:size},
the matrix $V$ is positive definite. The free table takes values
in $\Gamma^a$. Uniformly for $u\in\Gamma^a$ with $R(u)\le H$,
\begin{equation}\label{eq:local}
 \Prob(\fT=u)=
 \frac{d_\Gamma^a\exp(-R(u)^2/2)}
      {(n\sqrt{2\pi})^b\sqrt{\det V}}\bigl(1+O(\eps_n)\bigr).
\end{equation}
In particular every such $u$ occurs for sufficiently large $n$.
For each fixed $\rho>0$ there is $c_\rho>0$ such that
\begin{equation}\label{eq:tail}
 \Prob\bigl(R(\fT)>\rho H\bigr)
     =O_\rho\bigl(\exp(-c_\rho H^2)\bigr).
\end{equation}
The constants and order threshold depend only on $D,\Lambda,\delta$
and, in \eqref{eq:tail}, on $\rho$.
\end{theorem}

For two arrays write $T_1,T_2$ for the tables with the same class
sizes. Even when their means and covariances agree, their lattices
can be different. The resulting loss of overlap is as follows.

\newpage
\begin{theorem}[Overlap]\label[theorem]{thm:overlap}
Suppose both arrays satisfy the hypotheses of \cref{thm:local} and
have the same $\lambda$ and $G$. Set
\[
 K=\Gamma_1\cap\Gamma_2,\qquad
 J=\max\{[\Gamma_1:K],[\Gamma_2:K]\}.
\]
Then, uniformly,
\begin{equation}\label{eq:overlap}
 1-\TV(\law(T_1),\law(T_2))=J^{-a}\bigl(1+O(\eps_n)\bigr).
\end{equation}
In particular the distance is $O(\eps_n)$ for a common lattice.
\end{theorem}

The error in \eqref{eq:overlap} is relative even if $J^{-a}$ tends
to zero. We give an example with $J=2$ in \cref{sec:applications}.

\subsection{Mean and covariance}
For a letter $x$ on the first axis let $X_x$ be its random label and
put $\xi_{x\alpha}=\ind_{\{X_x=\alpha\}}-p_\alpha$ for $\alpha\ne0$.
Define $Y_y,\eta_y$ and $Z_z,\zeta_z$ analogously.

\begin{proposition}\label[proposition]{prop:moments}
For $n>1$, under the line sum condition and with arbitrary prescribed
class sizes, including zeros,
\begin{align*}
 \E\fT&=\mu,\\
 \Cov\bigl((\fT-\mu)/n\bigr)
  &=\left(\frac n{n-1}\right)^3
    \left(G-\frac{\lambda\lambda^\tp}{n}\right)
      \otimes C_p\otimes C_q\otimes C_r .
\end{align*}
\end{proposition}

\begin{proof}
The mean follows by independence of the axes. Expanding the three
indicators and using the line sums and fixed class sizes gives
\[
 \fT-\mu=\sum_{x,y,z}(A_{xyz}-\lambda/n)
                  \otimes\xi_x\otimes\eta_y\otimes\zeta_z .
\]
Each mixed term with one or two centred factors vanishes, and the
constant array $\lambda/n$ has zero contraction with the three
centred factors. On the first axis
$\E\xi_x\xi_{x'}^\tp$ is $C_p$ if $x=x'$ and $-C_p/(n-1)$ otherwise,
by exchangeability and $\sum_x\xi_x=0$. Thus the factor acting on
letter indices is $n/(n-1)$ times the orthogonal projection off the
constants. All three projections fix $A-\lambda/n$. Its Gram matrix
is $G-\lambda\lambda^\tp/n$, giving the formula.
\end{proof}

\section{Consequences for Latin squares and designs}\label{sec:applications}

\subsection{Simple arrays and perfect balance}
A simple orthogonal array with three columns, strength two and
index $s$ is a set of triples in which each ordered pair in any two
positions occurs exactly $s$ times. Equivalently, its incidence
array takes values zero and one and has line sum $s$. In the
terminology of Cavenagh, H\"am\"al\"ainen, Lefevre and
Stones~\cite{Multi} this gives a simple $s$-Latin square.

\begin{corollary}\label[corollary]{cor:balance}
Fix $s\ge1$. For common class sizes satisfying \eqref{eq:size},
the complete tables of any two such arrays have laws at distance
$O_s(\eps_n)$.
With $q$ equal classes on each axis, $2\le q\le h$, $q\mid n$ and
$q^3\mid sn^2$, we have
\begin{equation}\label{eq:simple}
 \Prob(T\equiv sn^2/q^3)
   =\bigl(1+O_s(\eps_n)\bigr)
     \frac{q^{3q(q-1)^2/2}}{(n\sqrt{2\pi s})^{(q-1)^3}}.
\end{equation}
The number of triples of partitions is given by the same multiplier
as in \cref{thm:equal}.
\end{corollary}

\begin{proof}
The mark $1$ occurs $sn^2$ times. We may take $D=1$, $\Lambda=s$,
$\delta=1$. Then $\Gamma=\Z$ and $G=s$, which proves the first
claim by \cref{thm:overlap}. At the centre, each entry has mean
$sn^2/q^3$. The divisibility condition makes the centre integral,
and the table constant at this value has the correct margins.

For positive proportions $p$ the matrix determinant lemma gives
\[
 \det C_p=\left(\prod_{\alpha\ne0}p_\alpha\right)
                \left(1-\sum_{\alpha\ne0}p_\alpha\right)
          =\prod_\alpha p_\alpha .
\]
This extends to zero proportions by continuity. For equal classes
$\det C_p=q^{-q}$. Taking the determinant in
\eqref{eq:parameters} now gives
\[
  \det V=s^{(q-1)^3}q^{-3q(q-1)^2}.
\]
Apply \eqref{eq:local} at $R=0$ to get \eqref{eq:simple}.
There are $n!/((n/q)!)^q$ equiprobable partitions on each axis.
\end{proof}

\begin{proof}[Proof of \cref{thm:latin,thm:equal}]
Take $A_{xyz}=\ind_{\{L(x,y)=z\}}$, which has $s=1$.
If there is just one class on an axis, the two tables agree
deterministically. Otherwise \cref{cor:balance} applies.
By \cref{prop:moments} the exact covariance in this case is
$(n/(n-1))^2V$. Using it at the centre inserts the factor
$(1-1/n)^{(q-1)^3}$ in \eqref{eq:simple}. This changes the answer by
a relative $O(q^3/n)=o(\eps_n)$, proving \eqref{eq:equal}.
For $q=2$ the arithmetic conditions are equivalent to $4\mid n$.
\end{proof}

\subsection{Several squares}
For a family of $D$ Latin squares $L_1,\ldots,L_D$ write
\[
 g_{de}=\frac1{n^2}\#\{(x,y):L_d(x,y)=L_e(x,y)\}.
\]
All the squares in one family use the same random row, column and
symbol classes. Call a cell private to $L_d$ if its symbol in
$L_d$ differs from its symbol in every other square at that cell.

\begin{corollary}\label[corollary]{cor:mols}
Fix $D$ and $\delta>0$. Suppose two families have the same matrix
$(g_{de})$ and each square in each family has at least $\delta n^2$
private cells. For common class sizes satisfying \eqref{eq:size},
the joint laws of their $D$ complete tables are within $O_{D,\delta}(\eps_n)$ in total
variation. For two families of $D$ mutually orthogonal Latin squares
the bound holds with a constant depending only on $D$.
\end{corollary}

\begin{proof}
Take $A_{xyz,d}=\ind_{\{L_d(x,y)=z\}}$. The line sum is the
all-ones vector, the absolute line sum is $D$ and $G=(g_{de})$.
Private cells give frequent marks equal to each coordinate vector.
Thus \cref{thm:overlap} applies with $\Gamma=\Z^D$.
Two orthogonal squares realize every ordered pair of symbols once.
They agree in exactly $n$ cells, so each square in such a family
has at least $n^2-(D-1)n$ private cells. Take $\delta=1/2$ for
large $n$.
\end{proof}

\subsection{Other encodings}
Choose three columns in a strength-two orthogonal array of index one.
All three projections onto pairs are bijective, so these columns
encode a Latin square. We treat one such choice at a time.

\begin{itemize}
\item In a Steiner triple system use all six orders of each triple
and include $(x,x,x)$ for each point $x$. Two entries in prescribed
positions determine the third, by the pair property for distinct
points and by the diagonal for equal points.
\item In a one-factorization of $K_{n+1}$ label the perfect matchings
by $n$ symbols and remove a vertex $\infty$. Enter the label of $xy$
at $(x,y)$ for $x\ne y$, and that of $x\infty$ at $(x,x)$. The
square is symmetric and every row is a permutation.
\item In a Latin hypercube fix all but two arguments. Every line in
the resulting section is a permutation, so the section is a Latin
square. A fixed number of such sections can be used in
\cref{cor:mols} under its hypotheses.
\end{itemize}
The row and column partitions are independent even when indexed by
the same points. For Steiner systems the symbol partition is a third
independent partition of those points. For comparison, if one set $S$
is used in all three roles, the diagonal contributes $\abs S$ and
every other contribution comes in multiples of six. Thus the count is
fixed modulo six.

\subsection{Equal covariances on different lattices}
On $\Z/n\Z$, $n\ge4$, let the mark be a function of $x+y+z$.
On four chosen residues take the values $(3,1,1,1)$ for one array
and $(2,2,2,0)$ for the other. Set all other values to zero. Every
line runs through all residues, so both arrays have $\lambda=6$
and $G=12$. Each nonzero value occurs at least $n^2$ times.
The lattices are $\Z$ and $2\Z$. For common class sizes satisfying
\eqref{eq:size}, \cref{thm:overlap} gives distance
$1-2^{-ijk}(1+O(\eps_n))$. Under this size condition the distance
tends to $1/2$ for two classes per axis and to one as $ijk\to\infty$,
despite identical means and covariances.

\section{Conditioning on the first two partitions}\label{sec:conditioning}

We now prove \cref{thm:local}. Constants denoted by $c,C$ may change
at each occurrence. Until the tail estimate they depend only on
$D,\Lambda,\delta$. We work throughout at sufficiently large $n$.

\subsection{Integer coordinates}
There are only finitely many possible marks since their $\ell^1$
norms are at most $\Lambda$. Hence there are only finitely many
possible lattices in \eqref{eq:lattice}. For each, choose a matrix
$S$ whose columns are an integer basis of $\Gamma$. Replacing
$A_{xyz}$ by $S^{-1}A_{xyz}$ keeps the marks integral and the
absolute line sums bounded by a constant. The frequent marks now
generate $\Z^D$. In particular each coordinate vector is an integer
linear combination of them with bounded sum of absolute coefficients.
This bound is uniform by the same finiteness argument.

Under this change $G$ becomes $S^{-1}G S^{-\tp}$ and each free block
is transformed by $S^{-1}$. Thus $R$ is unchanged and $\sqrt{\det V}$
is multiplied by $\abs{\det S}^{-a}=d_\Gamma^{-a}$. Since all table
entries belong to $\Gamma$, this accounts for support and for the
numerator in \eqref{eq:local}. For the rest of the proof of that
formula we take $\Gamma=\Z^D$ and use $\Lambda$ for a bound in these
coordinates.

The frequent marks give $G\succeq c I$, by summing their outer
products with weights at least $\delta$ and using finiteness.
Summing squared norms on lines gives $G\preceq C I$. For a vector
$w$ indexed by the nonzero colours, Cauchy--Schwarz gives
\[
  w^\tp C_p w\ge p_0\sum_{\alpha\ne0}p_\alpha w_\alpha^2
  \ge h^{-2}\norm w_2^2,\qquad C_p\preceq I .
\]
In particular, writing $B=G\otimes C_p\otimes C_q$, we have
\begin{equation}\label{eq:condition}
 c h^{-4} I\preceq B\preceq C I,\qquad
 c h^{-6} I\preceq V\preceq C I .
\end{equation}

\subsection{Independent colours}
Initially colour all letters independently with the probabilities
$p,q,r$ on the respective axes. Conditioning on each vector of class
sizes gives the required uniform law. On an axis with $i+1$ colours
and size vector $s=np$ the conditioning event has probability at least
$(n+1)^{-(i+1)}$. Indeed $s$ is a mode of the multinomial law.
From any other size vector $v$ move one letter from an excess colour
$\alpha$ to a deficient colour $\beta$. The probability ratio of the
new vector to the old one is
\[
 \frac{v_\alpha p_\beta}{(v_\beta+1)p_\alpha}\ge1 .
\]
Iteration reaches $s$, and there are at most $(n+1)^{i+1}$ vectors.
Thus conditioning on any of the three margins costs a factor at most
$\exp(O(h\log n))$ in an upper bound on a probability or a
nonnegative expectation.

We use the following elementary concentration estimate. If the
inputs to $F$ are independent and changing input $j$ changes its
value by at most $c_j$, then
\begin{equation}\label{eq:bd}
 \Prob(\abs{F-\E F}\ge t)\le
   2\exp\left(-\frac{t^2}{2\sum_j c_j^2}\right)
   \qquad(t>0)
\end{equation}
when $\sum_j c_j^2>0$. Expose the inputs in turn. Each increment of
the conditional mean is centred, given the past, and has absolute
value at most $c_j$. Convexity bounds its conditional exponential
moment at $s$ by $\cosh(sc_j)\le\exp(s^2 c_j^2/2)$. Multiply the
bounds, use Markov's inequality and optimize in $s$ for each sign.

\subsection{The coefficient of a symbol}
Define a vector $U_z$ with $Dij$ coordinates for each letter $z$
of the last axis by
\[
 U_{z,d\alpha\beta}=\sum_{x,y} A_{xyz,d}\xi_{x\alpha}\eta_{y\beta}.
\]
On the first two exact margins we have
\begin{equation}\label{eq:centred}
 \sum_z U_z=0,\qquad
 U_{z,d\alpha\beta}=
   \sum_{x,y} A_{xyz,d}\ind_{\{X_x=\alpha,Y_y=\beta\}}
       -n\lambda_d p_\alpha q_\beta .
\end{equation}
For the first identity sum the marks over $z$ first. For the second,
expand both centred factors and sum over a letter in each term with
a missing indicator.

Keep the final colours independent and put
\[
 W=\frac1n\sum_z U_z\otimes\zeta_z,\qquad
 M=\frac1{\sqrt n}\sum_z\zeta_z,\qquad
 \wh B=\frac1{n^2}\sum_z U_z U_z^\tp .
\]
On $M=0$, \eqref{eq:centred} gives $W=(\fT-\mu)/n$.
Conditionally on the first two partitions the joint vector $(W,M)$
has mean zero and covariance
\begin{equation}\label{eq:block}
 \wh V=(\wh B\otimes C_r)\oplus C_r .
\end{equation}
The cross term vanishes by $\sum_z U_z=0$.
We shall compare $\wh V$ to $V_*=V\oplus C_r$ and invert jointly
in all $m=b+k$ coordinates. The two estimates needed for that
comparison are proved next.

\section{Concentration of the conditional covariance}\label{sec:gram}

\begin{lemma}\label[lemma]{lem:gram}
For a constant $C_0\ge1$ let $\cE$ be the event
\begin{equation}\label{eq:good}
 \max_z\norm{U_z}_1\le C_0\sqrt n\,H,\qquad
 \max_{\ell,\ell'}\abs{\wh B_{\ell\ell'}-B_{\ell\ell'}}
        \le C_0 H^3/\sqrt n .
\end{equation}
One can choose $C_0$ so that $\Prob(\cE^c)\le\exp(-4H^2)$
both before and after conditioning on the first two margins.
\end{lemma}

\begin{proof}
Work first with independent colours. We can make each individual
exceptional probability at most $2\exp(-12H^2)$ in applications of
\eqref{eq:bd} by increasing the constant at that step. We detail the
losses from combining these bounds.

For fixed $z$ and $\sigma\in\{-1,1\}^{Dij}$ the variable
$\ip{\sigma}{U_z}$ has mean zero. Changing one row colour costs at
most $4\Lambda$ by the line bound, since the change of a centred
colour vector and each centred vector have $\ell^1$ norm at most
two. The same holds for columns. Apply \eqref{eq:bd} at $C\sqrt n H$
and take a union over $z$ and all $2^{Dij}$ signs. Maximizing over the
signs gives the first bound of \eqref{eq:good}.

Fix $\ell=(d,\alpha,\beta)$ and
$\ell'=(d',\alpha',\beta')$. Before conditioning,
$\E\wh B_{\ell\ell'}=B_{\ell\ell'}$ since in the expansion only
terms using the same row and the same column have nonzero expectation.
Write
\begin{align*}
 n^2\wh B_{\ell\ell'}&=\sum_{y,y'} K_{yy'}\eta_{y\beta}\eta_{y'\beta'},\\
 K_{yy'}&=\sum_{z,x,x'}A_{xyz,d} A_{x'y'z,d'}
                         \xi_{x\alpha}\xi_{x'\alpha'} .
\end{align*}

\emph{The diagonal.}
In the sum with $y=y'$ changing one colour of either axis costs
$O(n)$. For instance, with $x$ fixed in the first position, the
absolute weight is bounded by
\[
 \sum_{y,z}\abs{A_{xyz,d}}\sum_{x'}\abs{A_{x'yz,d'}}\le n\Lambda^2.
\]
The bound with $y$ fixed follows by summing both row indices at each
$z$. Thus the diagonal differs from its mean by at most
$Cn^{3/2}H$ outside the stated exception.

\emph{Coefficients off the diagonal.}
For each $y\ne y'$ changing one row colour in $K_{yy'}$ costs
$O(1)$. Fixing $x$ now leaves absolute weight at most
$\sum_z\abs{A_{xyz,d}}\Lambda\le\Lambda^2$, and the second position
has the same bound. Consequently we may fix the row colours with
\[
  \max_{y\ne y'}\abs{K_{yy'}-\E K_{yy'}}\le C\sqrt n\,H
\]
after a union over at most $n^2$ exceptions.
Individual means can be of order $n$. We use instead
\begin{equation}\label{eq:rowmean}
  \sum_{y'}\abs{\E K_{yy'}}\le
  \sum_{z,x}\abs{A_{xyz,d}}\sum_{y'}\abs{A_{xy'z,d'}}
  \le n\Lambda^2 ,
\end{equation}
since only $x=x'$ contributes to the expectation.

\emph{A cut of the columns.}
For a fixed set $S$ of columns consider the sum with $y\in S$
and $y'\notin S$. For each $y\in S$ expose the colours outside $S$.
In
\[
  F_y=\sum_{y'\notin S} K_{yy'}\eta_{y'\beta'}
\]
the mean part of the coefficients contributes at most $n\Lambda^2$
by \eqref{eq:rowmean}. The remaining sum has mean zero and differences
at most $C\sqrt n H$. By \eqref{eq:bd} and a union over $y$,
we have $\max_{y\in S}\abs{F_y}\le C n H^2$ except on at most
$n$ exceptional events. Fix these outside colours. The cut sum
$\sum_{y\in S}\eta_{y\beta}F_y$ now has mean zero and is bounded in
absolute value by $t=Cn^{3/2}H^3$ outside one more exception.

Choose $S$ with independent fair bits. Given all colours, the
expected cut sum is one quarter of the entire off-diagonal sum.
Every cut sum has absolute value at most $C n^3$ by the line
bounds. If the absolute off-diagonal sum exceeds $8t$, the
conditional probability that the absolute cut sum exceeds $t$
is at least $t/(Cn^3)$. Averaging therefore costs only a polynomial
factor. The off-diagonal sum has mean zero before conditioning.
Combining the two parts and dividing by $n^2$ proves the second
bound of \eqref{eq:good}.

The losses from the cuts and coordinate pairs are polynomial in $n$.
The logarithms of the sign count and the conditioning factors are
$O(h^2+h\log n)=o(H^2)$. This proves the claimed probability.
\end{proof}

On $\cE$ and the first two exact margins we obtain
\begin{equation}\label{eq:relative}
 (1-\tau)V_*\preceq\wh V\preceq(1+\tau)V_*,
 \qquad \tau=C h^6H^3/\sqrt n .
\end{equation}
Indeed $\norm{\wh B-B}_{\op}\le C h^2H^3/\sqrt n$ by the dimension
of $B$. Divide by the lower bound in \eqref{eq:condition} for $B$,
then tensor the resulting inequalities with $C_r$ and add the margin
block. Comparing the forms before tensoring saves the cost of
inverting the third colour covariance.

\section{Expansion about a central target}\label{sec:central}

Write $Q(s)=s^\tp V_*s$ on $\R^m$. In this section the first
two partitions are fixed on $\cE$ and $\E_Z$ denotes expectation over
the independent symbol colours. Define
\[
  \Phi(\theta)=\E_Z\exp\bigl(\theta^\tp(W,M)\bigr),\qquad \theta\in\C^m .
\]

\begin{lemma}\label[lemma]{lem:expansion}
For real $w,s$ with $Q(w),Q(s)\le H^2$ we have, uniformly,
\[
 \Phi(w+\ii s)=
 \exp\bigl((w+\ii s)^\tp V_*(w+\ii s)/2\bigr)
      \bigl(1+O(\eps_n)\bigr).
\]
\end{lemma}

\begin{proof}
Put $\theta=w+\ii s$ and let $L_z$ denote the contribution of
symbol $z$ to $\theta^\tp(W,M)$. The $L_z$ are independent and
centred. From \eqref{eq:condition}, $\norm\theta_2\le C h^3H$.
Using \eqref{eq:good}, $\norm{\zeta_z}_1\le2$ and
\eqref{eq:relative} we obtain
\[
 \max_z\abs{L_z}\le C h^3H^2/\sqrt n=:u_0,\qquad
 \sum_z\E_Z\abs{L_z}^2
       =\theta^*\wh V\theta\le 3H^2.
\]
Here $u_0=o(1)$. Write $a_z=\E_Z L_z^2/2$.
The exponential series gives
\[
 \abs{e^{-a_z}\E_Z e^{L_z}-1}\le
 C\bigl(u_0\E_Z\abs{L_z}^2+\abs{a_z}^2\bigr)
 \le C u_0\E_Z\abs{L_z}^2 .
\]
In fact the terms of degree at least three in $\E_Z e^{L_z}$ have
the first bound, and $\abs{a_z}\le u_0^2/2$.
Using $\abs{\prod_z(1+d_z)-1}\le\exp(\sum_z\abs{d_z})-1$ now yields
\[
 \Phi(\theta)=\exp(\theta^\tp\wh V\theta/2)
                     \bigl(1+O(u_0H^2)\bigr).
\]
By \eqref{eq:relative}, for $D_0=\wh V-V_*$ the operator norm of
$V_*^{-1/2}D_0V_*^{-1/2}$ is at most $\tau$. Hence
$\abs{\theta^\tp D_0\theta}\le\tau(Q(w)+Q(s))$.
The two errors together are
\[
 O\left(\frac{h^3H^4+h^6H^5}{\sqrt n}\right)=O(\eps_n).
 \qedhere
\]
\end{proof}

For the target $u$ with $R=R(u)\le H$ put $v_*=(v,0)$ and
$w=V_*^{-1}v_*$. Then $Q(w)=R^2$. The choice of tilt cancels the
linear term, giving for $Q(s)\le H^2$
\begin{equation}\label{eq:tilt}
 e^{-R^2-\ii s^\tp v_*}\Phi(w+\ii s)
     =e^{-R^2/2-Q(s)/2}\bigl(1+O(\eps_n)\bigr).
\end{equation}
For $Q(w)\le H^2$ the tilt by $\exp(w^\tp(W,M))$ preserves
independence of the $Z_z$. Each tilted probability $\pi_{z\gamma}$
lies between $r_\gamma/2$ and $2r_\gamma$, since the real exponent
from a single symbol has absolute value at most $u_0$.
In particular $\Phi(w)\le 2\exp(Q(w)/2)$ by \cref{lem:expansion}.

\section{Frequencies outside the ellipsoid}\label{sec:outside}

Let $t\in[-\pi,\pi]^b$, $y'\in[-\pi,\pi]^k$ and
$s=(nt,\sqrt n\,y')$. We use $\E_{X,Y}$ for the average over the
first two \emph{exact} partitions. The following estimate is pointwise
in frequency. This is important because the rows used to obtain
cancellation may depend on $t$.

\begin{lemma}\label[lemma]{lem:outer}
If $Q(s)>H^2$ and $Q(w)\le H^2$, then
\begin{equation}\label{eq:outer}
 \E_{X,Y}\bigl[\ind_{\cE}\abs{\Phi(w+\ii s)}\bigr]
       \le C\exp(Q(w)/2-cH^2).
\end{equation}
\end{lemma}

\begin{proof}
On $\cE$ divide by $\Phi(w)$ to obtain a characteristic function
under the tilted law. Relative to the reference colour, the phases
at symbol $z$ are
\[
 \theta_{z\gamma}=y'_\gamma+
   \sum_{d,\alpha,\beta}t_{d\alpha\beta\gamma}U_{z,d\alpha\beta},
 \qquad \theta_{z0}=0
\]
where the displayed formula with $t$ is for $\gamma\ne0$.
For any probability vector $\pi$,
\begin{equation}\label{eq:circle}
 \abs{\sum_\gamma\pi_\gamma e^{\ii\theta_\gamma}}^2
 =1-\sum_{\gamma,\gamma'}\pi_\gamma\pi_{\gamma'}
        (1-\cos(\theta_\gamma-\theta_{\gamma'})).
\end{equation}
Keeping the two ordered pairs between zero and one fixed
$\gamma\ne0$ bounds the product of the moduli by
\begin{equation}\label{eq:one-colour}
 \exp\left(-\frac1{4h^2}\sum_z(1-\cos\theta_{z\gamma})\right).
\end{equation}

\emph{Small block frequencies.}
Suppose $U=\norm t_\infty\le 1/(4C_0\sqrt n H)$.
On $\cE$, $\abs{\theta_{z\gamma}-y'_\gamma}\le1/4$.
If $\abs{y'_\gamma}\ge1$ for some $\gamma$, the distance of each
such phase to $2\pi\Z$ is at least $3/4$, so
\eqref{eq:one-colour} gives $\exp(-cn/h^2)$.
Otherwise all phase differences have absolute value at most $5/2$.
Use $1-\cos x\ge c x^2$ in this interval and
$\pi_{z\gamma}\ge r_\gamma/2$ in \eqref{eq:circle}, retaining all
pairs. The sum of the variances of the phases under the original
symbol laws is $s^\tp\wh V s$. Thus the product of the moduli is at
most $\exp(-c s^\tp\wh V s)\le\exp(-c' H^2)$ by \eqref{eq:relative}.

\emph{Choice of a mark.}
Suppose now that $U>1/(4C_0\sqrt n H)$ and choose an entry
$(d_*,\alpha_*,\beta_*,\gamma_*)$ attaining $U$.
Write $F_{\alpha\beta}=(t_{d\alpha\beta\gamma_*})_{d=1}^D$,
extended by zero when either label is zero. There is a frequent
mark $v_0$ with
\begin{equation}\label{eq:mark}
 \dist(\ip{v_0}{F_{\alpha_*\beta_*}},2\pi\Z)\ge cU .
\end{equation}
Indeed, write the $d_*$th unit vector as the bounded integer
combination of frequent marks from \cref{sec:conditioning}. Use
subadditivity of distance modulo $2\pi$ and
$\abs{t_{d_*\alpha_*\beta_*\gamma_*}}\le\pi$.

For arbitrary colourings on the first two axes define
\[
 \theta_z=c_*+\sum_{x,y}\ip{A_{xyz}}{F_{X_x Y_y}},\qquad
 P(X,Y)=\sum_z(1-\cos\theta_z),
\]
where
$c_*=y'_{\gamma_*}-n\sum_{\alpha,\beta}p_\alpha q_\beta
                         \ip{\lambda}{F_{\alpha\beta}}$.
By \eqref{eq:centred}, $\theta_z=\theta_{z\gamma_*}$ on the exact
margins. We estimate the lower tail of $P$ under independent
colourings, with no restriction to $\cE$.

\emph{Isolating rows.}
Set $\ell=\lfloor h^{13}\rfloor$. Choose a set $S$ of $\ell$ rows
so that at least $c\ell n$ occurrences of $v_0$ in these rows are
isolated. Here $(x,y,z)$ is isolated if $A_{x'yz}=0$ for every
$x'\in S\setminus\{x\}$. To see that such a set exists, choose it
uniformly. Each occurrence has probability $\ell/n$ of inclusion.
Given inclusion, the probability of a conflict is at most
$\Lambda(\ell-1)/(n-1)$, since each nonzero mark has norm at least one.
The expected number of isolated occurrences is at least
$\delta \ell n/2$ for large $n$.

Replace the colours on $S$ by independent copies, giving $X'$ and
phases $\theta'_z$. For any $t_0>0$, Cauchy--Schwarz after conditioning
on $Y$ and the rows outside $S$ gives
\begin{align}
 \Prob(P(X,Y)\le t_0)^2
 &\le\Prob(P(X,Y)\le t_0,\ P(X',Y)\le t_0)\notag\\
 &\le\Prob\left(\sum_z(1-\cos(\theta_z-\theta'_z))\le4t_0\right).
 \label{eq:resample}
\end{align}
The second bound follows by squaring the triangle inequality for
the three points $e^{\ii\theta_z},1,e^{\ii\theta'_z}$.
Only the rows of $S$ enter the phase differences.

Call a row $x\in S$ active when $(X_x,X'_x)=(\alpha_*,0)$.
Let $N_z$ count isolated occurrences of $v_0$ in active rows
with last letter $z$. Each pair of row colours is independent of
the other pairs and has probability at least $h^{-2}$ of being
active. The expectation of $\sum_zN_z$ is at least $c \ell n/h^2$
and changing one pair costs at most $\Lambda n$.
By \eqref{eq:bd},
\[
  \sum_z N_z\ge c' \ell n/h^2
  \quad\text{except with probability at most }2e^{-c \ell/h^4}.
\]

\emph{Exposing the columns.}
Fix the row pairs satisfying this bound and write
$\Delta_z=\theta_z-\theta'_z$. For a given $z$ the contributions
to $\Delta_z$ from different columns are independent. In each of
the $N_z$ isolated columns, the contributions for labels $\beta_*$
and zero differ by $\ip{v_0}{F_{\alpha_*\beta_*}}$. The characteristic
factor therefore has modulus at most $\exp(-cU^2/h^2)$ by
\eqref{eq:circle} and \eqref{eq:mark}, using
$1-\cos x\ge c\,\dist(x,2\pi\Z)^2$.
Since $N_z\le\Lambda \ell$, putting $M_0=\min(1,\ell U^2)$ gives
\[
 \E_Y(1-\cos\Delta_z)
 \ge 1-\exp(-c N_z U^2/h^2)
 \ge c'\frac{N_z M_0}{\ell h^2}.
\]
For the last inequality use $1-e^{-x}\ge c\min(1,x)$ for $x\ge0$.
Summing gives a lower bound $cn M_0/h^4$ on the mean.

Changing one column colour affects at most $\Lambda \ell$ symbols.
For each, the phase difference before and after the change has
absolute value at most $2\Lambda \ell U$, by summing first over the
columns in each selected row. Its change is at most $4\Lambda U$
by summing over rows at the changed column and fixed symbol.
The bound
\[
  \abs{\cos x-\cos y}\le
  \min\bigl(2,\abs{x-y}\max(\abs x,\abs y)\bigr)
\]
therefore bounds the change for each affected symbol by
$C\min(1,\ell U^2)=CM_0$. The total change is at most $C\ell M_0$. By \eqref{eq:bd}, a drop below half its mean has
probability at most $2\exp(-cn/(\ell^2 h^8))$.

\emph{Combining the bounds.}
Take $t_0=c_1 nM_0/h^4$ with $c_1$ sufficiently small in
\eqref{eq:resample}. Taking the square root only changes the constants
in the exponential bounds. The exponents just obtained and the
exponent from \eqref{eq:one-colour} when $P>t_0$ satisfy
\begin{align*}
 \ell/h^4&\ge c h^9,\qquad n/(\ell^2 h^8)\ge h^6,\\
 nM_0/h^6&\ge c\min\{n/h^6,\ell/(H^2h^6)\}\ge c' H^2 .
\end{align*}
Here we used $n=h^{40}$ and the lower bound on $U$.
The cost of conditioning on the two margins is $\exp(o(H^2))$.
We may then restrict to $\cE$ in the nonnegative majorant
\eqref{eq:one-colour}. Multiplying by
$\Phi(w)\le 2\exp(Q(w)/2)$ on this event proves \eqref{eq:outer}.
\end{proof}

\section{Inversion and tails}\label{sec:inversion}

We finish the proof of \cref{thm:local} in integer coordinates.
Keep the first two margins exact and the symbol colours independent.
For $R=R(u)\le H$ use the tilt $w=V_*^{-1}v_*$ of
\eqref{eq:tilt}. Set
\[
 \D=[-\pi n,\pi n]^b\times[-\pi\sqrt n,\pi\sqrt n]^k .
\]
Then
\begin{equation}\label{eq:invert}
\begin{split}
 \Prob(\fT=u,M=0,\cE)
 &=\frac{1}{(2\pi)^m n^b n^{k/2}}\\
 &\quad{}\times\int_{\D}
 e^{-R^2-\ii s^\tp v_*}\,
 \E_{X,Y}\bigl[\ind_{\cE}\Phi(w+\ii s)\bigr]\,ds .
\end{split}
\end{equation}
Indeed, for each outcome integrate the last $k$ frequencies first.
The entries of $\sqrt n M$ are integer discrepancies in class sizes,
so this integral kills every outcome with a wrong margin.
When $M=0$, the first $b$ discrepancies $n(W-v)$ equal $\fT-u$
and are integral. The remaining integrals test their vanishing.
On the target $w^\tp(W,M)=R^2$, cancelling the real prefactor.
This order of inversion permits nonintegral centred coefficients.

By \eqref{eq:condition}, $\{s:Q(s)\le H^2\}$ lies in $\D$.
On this ellipsoid the integrand in \eqref{eq:invert} is
\[
 e^{-R^2/2-Q(s)/2}(1+O(\eps_n))
\]
by \eqref{eq:tilt} and \cref{lem:gram}. The integral of
$e^{-Q(s)/2}$ over $\R^m$ is
$I=(2\pi)^{m/2}/\sqrt{\det V_*}\ge e^{-Cm}$.
The Gaussian integral omitted outside the ellipsoid is at most
$2^{m/2}\exp(-H^2/4)I$, by retaining half the exponent to integrate.
The integral of the original integrand there has modulus at most
$C\operatorname{vol}(\D)\exp(-R^2/2-cH^2)$ by \cref{lem:outer}.
Both errors are negligible relative to $\eps_n e^{-R^2/2}I$, since
\begin{equation}\label{eq:volume}
 m\log n=O(h^3\log n)=o(H^2).
\end{equation}
Thus the joint probability is
\[
 \frac{e^{-R^2/2}(1+O(\eps_n))}
      {(2\pi)^{m/2}n^b n^{k/2}\sqrt{\det V_*}} .
\]
This is at least $\exp(-H^2/2-O(m\log n))$. Restoring
$\cE^c$ costs at most $\exp(-4H^2)$ in absolute probability.

It remains to divide by the probability of the last margin.
For clarity we give the same inversion argument in dimension $k$.
On $s^\tp C_r s\le H^2$ the symbol characteristic function has
the expansion of \cref{lem:expansion} with $w=0$ and zero block
frequencies. One can fix any pair in $\cE$ here, since the margin
function is independent of that pair and \cref{lem:gram} gives
positive probability to $\cE$. Outside this ellipsoid the
small-block-frequency part of \cref{lem:outer} gives $Ce^{-cH^2}$.
Integrating on $[-\pi\sqrt n,\pi\sqrt n]^k$ yields
\[
 \Prob(M=0)=\frac{1+O(\eps_n)}
                  {(2\pi n)^{k/2}\sqrt{\det C_r}} .
\]
Since $\det V_*=\det V\det C_r$, the quotient proves
\eqref{eq:local}.

For \eqref{eq:tail} it suffices to take $0<\rho\le1$. For a target
with $R>\rho H$ put $w=(\rho H/R)V_*^{-1}v_*$.
Then $Q(w)=\rho^2H^2$ and on $\{\fT=u,M=0\}$ the exponent
$w^\tp(W,M)=\rho HR$ exceeds $\rho^2H^2$. The real case of
\cref{lem:expansion} bounds the probability of this target and the
correct margin on $\cE$ by $2\exp(-\rho^2H^2/2)$. There are at most
$(1+2\Lambda n^2)^b$ possible integer targets by \eqref{eq:lines}.
Sum the bound, restore $\cE^c$ and condition on the last margin.
The cost has logarithm $o(H^2)$ by \eqref{eq:volume}, proving the
tail assertion. This completes the proof of \cref{thm:local}.

\section{Comparing two lattices}\label{sec:overlap}

\begin{proof}[Proof of \cref{thm:overlap}]
Work in the original coordinates. The two tables have the same
reconstruction map from their free coordinates. Hence the overlap
of the full laws equals
\begin{equation}\label{eq:minima}
 \sum_u\min(P_1(u),P_2(u)),\qquad
 P_d(u)=\Prob(\fT_d=u).
\end{equation}
Indeed, for two probability masses the set on which the first
dominates the second attains the variation distance. The sum in
\eqref{eq:minima} can be restricted to $K^a$. Both arrays have
the same $V,\mu,R$.

Put $j_d=[\Gamma_d:K]$ for $d=1,2$ and let
$\cB=\{u\in K^a:R(u)\le H/2\}$. Each $j_d$ is bounded, and we
can choose bounded representatives of $\Gamma_d/K$ containing
zero, since only finitely many pairs of lattices occur.
Choose a representative in each block to make a vector $y$.
Then $\norm y_2\le C\sqrt a$. The original coordinates also
satisfy \eqref{eq:condition}, so
\begin{equation}\label{eq:shifts}
 \abs{R(u+y)-R(u)}\le \norm{V^{-1/2}y}_2/n
       \le C h^3\sqrt a/n\le C h^{9/2}/n .
\end{equation}
For $u\in\cB$ the translate has radius at most $H$, and the
two squared radii differ by $O(h^{25/4}/n)=o(\eps_n)$.
By \cref{thm:local},
\[
  P_d(u+y)=(1+O(\eps_n))P_d(u).
\]
The $j_d^a$ translates of $\cB$ are disjoint and cover every
point of $\Gamma_d^a$ of radius at most $H/3$, by subtracting
its representative and using \eqref{eq:shifts}. Summing and
applying \eqref{eq:tail} at $\rho=1/3$ gives
\[
  \sum_{u\in\cB}P_d(u)=j_d^{-a}(1+O(\eps_n)).
\]

Choose $d$ with $j_d=J$. Since
$d_{\Gamma_d}j_d=[\Z^D:K]$, this $d$ gives the smaller of the two
leading terms in \eqref{eq:local}, allowing equality.
Thus on $\cB$ the minimum in \eqref{eq:minima} is
$(1+O(\eps_n))P_d(u)$. The rest of the sum is $O(e^{-cH^2})$
by the tail at $\rho=1/2$. This is $o(\eps_n J^{-a})$ since
$a=O(h^3)$ and $J$ is bounded.
\end{proof}

\section{The critical modulus}\label{sec:congruences}

Return to a single Latin square. We now fix $i,j,k\ge1$ and
$\eta>0$. Every class has proportion at least $\eta$. For each of
the $b=ijk$ free counts choose a modulus $\ell_d\ge2$.
Write $P=\max_d\ell_d$ and $M=\prod_d\ell_d$.
For a vector $a$ of residues let
\[
  p(a)=\Prob\bigl(\fT_d\equiv a_d\pmod{\ell_d}
                   \text{ for all }d\bigr).
\]

\begin{theorem}\label[theorem]{thm:moduli}
There is a constant $C=C(i,j,k,\eta)$ such that for all large $n$
and $CP\le n$,
\begin{equation}\label{eq:boxes}
 \max_a\abs{M p(a)-1}\le C(P/n+\eps_n).
\end{equation}
Along any sequence of orders tending to infinity, with the squares,
sizes and moduli allowed to vary,
\[
 \max_a\abs{M p(a)-1}\longrightarrow0
 \quad\Longleftrightarrow\quad P=o(n).
\]
\end{theorem}

Only free counts are used, since the margins impose congruences
on the entire table. For one block we also give the profile at the
transition. The use of a periodic Gaussian in estimates of residues
has precedents for sums of independent variables, for example
Weber~\cite[Section~4]{Weber} for Bernoulli sums.

\begin{proposition}\label[proposition]{prop:profile}
Let $Y$ count the cells in a block determined by independent uniform
subsets of rows, columns and symbols of proportions
$p_1,p_2,p_3\in[\eta,1-\eta]$. Put
\[
 \mu=n^2p_1p_2p_3,\qquad v=\prod_{d=1}^3p_d(1-p_d),\qquad
 v_n=\left(\frac n{n-1}\right)^2v .
\]
For every integer $\ell\ge2$ and residue $a$,
\begin{equation}\label{eq:theta}
\begin{split}
 \ell\Prob(Y\equiv a\!\!\pmod\ell)
 &=\sum_{j\in\Z}\exp\left(-\frac{2\pi^2 v_n n^2 j^2}{\ell^2}\right)
              \cos\left(\frac{2\pi j(\mu-a)}{\ell}\right)\\
 &\quad{}+O_\eta\bigl((1+(\ell/n)^2)\eps_n\bigr).
\end{split}
\end{equation}
The error is uniform. In particular it tends to zero for
$\ell=O(n)$. For all $\ell\ge2$ we also have
\begin{equation}\label{eq:peak}
 \ell\Prob(Y\equiv\lfloor\mu\rfloor\!\!\pmod\ell)
 \ge 1+\exp(-2\pi^2 n^2/\ell^2)-O_\eta(\eps_n).
\end{equation}
\end{proposition}

\begin{proof}
Use two classes on each axis. By \cref{thm:local} the central
masses are within relative $O(\eps_n)$ of
$g_W(y-\mu)=W^{-1/2}\exp(-\pi(y-\mu)^2/W)$,
where $W=2\pi v n^2$. The central region is
$2\pi(y-\mu)^2/W\le H^2$ and the remaining probability is
$O(e^{-cH^2})$.

For $A=W/\ell^2$ and $z=(\mu-a)/\ell$, Poisson summation gives
\[
 \ell\sum_{s\in\Z}g_W(a+\ell s-\mu)
   =\sum_{j\in\Z}e^{-\pi A j^2}\cos(2\pi jz)=:\Theta(A,z).
\]
All series here converge absolutely. The terms with $j\ne0$
are bounded in absolute value by $1/(\pi A j^2)$, so
$\abs{\Theta(A,z)-1}\le C/A$.
Outside the central region $g_W\le 2e^{-H^2/4}g_{2W}$ on the
same arguments. Write $p_a=\Prob(Y\equiv a\pmod\ell)$.
Summing the central errors and the two tails gives
\begin{equation}\label{eq:periodize}
 -C\eps_n\Theta(A,0)
 \le \ell p_a-\Theta(A,z)
 \le C\eps_n\Theta(A,0)+C\ell e^{-cH^2},
\end{equation}
using $\Theta(2A,0)\le\Theta(A,0)$ in the lower bound.
Since $v\ge\eta^6$, $\Theta(A,0)=O_\eta(1+(\ell/n)^2)$.
The last term in \eqref{eq:periodize} is absorbed in the error
of \eqref{eq:theta} by $\ell\le n(1+(\ell/n)^2)$.

To replace $v$ by $v_n$ set $r_0=(n/(n-1))^2$. For $u\ge0$,
\[
 0\le e^{-u}-e^{-r_0u}\le (r_0-1)u e^{-u}
        \le 2(r_0-1)e^{-u/2}.
\]
Thus the change is at most $O(n^{-1})\Theta(A/2,0)$, as required.

For $a=\lfloor\mu\rfloor$, pair $s$ and $-s$ in the Gaussian sum.
Their arithmetic mean dominates their geometric mean
$e^{-\pi(a-\mu)^2/W}g_W(\ell s)$. Hence
$\Theta(A,z)\ge(1-\pi/W)\Theta(A,0)$.
By \eqref{eq:periodize},
\[
 \ell p_a\ge (1-O_\eta(\eps_n))\Theta(A,0)
       \ge(1-O_\eta(\eps_n))(1+e^{-2\pi^2 n^2/\ell^2}),
\]
where the last step uses $v\le1$ and the terms $j=0,1$.
This proves \eqref{eq:peak}, including moduli much larger than $n$.
\end{proof}

\begin{proof}[Proof of \cref{thm:moduli}]
For necessity, summing over the other residues shows that the
relative error for any one coordinate is at most the maximum
joint relative error. Each chosen class on its axis is a uniform
subset of its prescribed size, since every permutation of the
letters preserves the law and acts transitively on subsets of that
size. The three subsets are independent. Apply \eqref{eq:peak} to
a coordinate attaining $P$, which may change with the order.
If $P\ge c n$ along a subsequence, its error stays bounded away
from zero.

We prove sufficiency with the estimate \eqref{eq:boxes}. Let
$f(y)=\Prob(\fT=y)$ on $\Z^b$ and let $g(y)$ be the leading term
in \eqref{eq:local}. Fix the residues $a$. For each $y\in\Z^b$
choose $x=x(y)$ with $x_d\equiv a_d\pmod{\ell_d}$ and
$0\le y_d-x_d<\ell_d$ for all $d$. Every point in the specified residue
class has $M$ preimages. Thus
\begin{equation}\label{eq:round}
  M p(a)-1=\sum_{y\in\Z^b}\bigl(f(x(y))-f(y)\bigr).
\end{equation}

The eigenvalues of $V$ are bounded above and away from zero in
terms of $\eta$. Put $B=C_1P/n$ and take $C_1$ sufficiently large
that $\abs{R(x)-R(y)}\le B$. Assume $B\le1/4$. For each $y$ put
$z=\lfloor(y+\mu)/2\rfloor$ coordinatewise and write
$X=R(x)^2$, $Y=R(y)^2$, $Z=R(z)^2$. By the triangle inequality in
the norm defining $R$,
\[
 \abs{X-Y}\le B(Y+2),\qquad Z\le Y/2+2.
\]
Indeed $\abs{X-Y}\le B(2\sqrt Y+B)$, and
$R(z)\le R(y)/2+O(1/n)$. If $R(y)\le H/2$, all three points
lie in the central region. Furthermore
\[
  (Y+2)\max(e^{-X/2},e^{-Y/2})\le C_2 e^{-Z/2}
\]
by $X\ge3Y/4-1/2$. Consequently
\begin{align*}
 \abs{f(x)-f(y)}
 &\le C\eps_n(g(x)+g(y))+\tfrac12\abs{X-Y}\max(g(x),g(y))\\
 &\le C(\eps_n+B)g(z)\le C'(\eps_n+B)f(z).
\end{align*}
The contraction $y\mapsto z$ has at most $2^b$ preimages at each
point. This bounds the sum over $R(y)\le H/2$ in
\eqref{eq:round} by $O(\eps_n+B)$ in absolute value.

If $R(y)>H/2$, then $R(x)>H/3$ for all large $n$. The contribution
of these terms is at most $C(M+1)e^{-cH^2}$ by \eqref{eq:tail}.
Since $M\le n^b$ and $b$ is fixed, this is $o(\eps_n)$.
Increasing $C$ in \eqref{eq:boxes} absorbs both the constants
and the restriction on $B$.
\end{proof}

\leansection
\section*{Use of artificial intelligence}

The author directed the project and selected the results.
Astra 6.3, used through Codex, developed the original arguments for
Latin squares. It also developed the proof by conditioning, extended the
results to vector arrays and different lattices, wrote the manuscript and
the Lean proofs, and checked references. Separate sessions reviewed the
arguments and the manuscript and audited the formal statements. Claude Opus 5.6 (Anthropic) was used for a last literature
search, a last check of the formal statements and small edits of the text.
No human expert has reviewed the proofs.

\end{document}